\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Both Liouville signs on monic quadratic polynomials},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\T}{\mathbb R/\mathbb Z}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\question}[1]{\par\medskip\noindent\textbf{#1}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\HH}{\mathcal H}
\newcommand{\OO}{\mathcal O}
\newcommand{\NN}{\mathrm N}
\newcommand{\PP}{\mathcal P}
\newcommand{\ra}{\mathfrak a}
\newcommand{\rb}{\mathfrak b}
\newcommand{\rd}{\mathfrak d}
\newcommand{\rp}{\mathfrak p}
\newcommand{\rr}{\mathfrak r}
\newcommand{\rv}{\mathfrak v}
\newcommand{\EE}{\mathbb E}
\newcommand{\prob}{\mathbb P}
\newcommand{\HHp}{\mathcal H^*}
\newcommand{\prim}{\mathrm{prim}}
\begin{document}
\begin{center}
{\LARGE\bfseries Both Liouville signs on monic\\[3pt]
quadratic polynomials\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Let $F$ be a fixed monic irreducible quadratic in $\Z[x]$.
For each sign $s$ we give a lower bound of
\[
        X(\log X)^{1-2\log 2}\exp(-C\sqrt{\log\log X})
\]
for the number of $n$ in $(c_F X,X]$ with $\lambda(F(n))=s$,
for some $0<c_F<1$ and $C>0$ depending on $F$.
One can require the values to have $2\log\log X+
O_F(\sqrt{\log\log X})$ distinct prime factors. On this set
the logarithmic exponent is the same
for the two signs and for the count without a sign condition.
For $n^2+1$ the lower bound holds uniformly with $\lambda$
replaced by any completely multiplicative sign function $f$
satisfying $f(2)=-1$. If only $f(p)=-1$ is prescribed,
at a prime $p\equiv1\bmod4$ of size $X^{\theta+o(1)}$,
$0<\theta<1$, the minimum number of negative values up to
$X$ is $X^{1-\theta+o(1)}$.

We colour the reduced fractions in a Farey sequence by the
Liouville sign of a quadratic norm. Two neighbours give a
factorisation of a value of $F$. To obtain enough neighbours
of opposite colours, we show that almost all short sectors in
a quadratic field, real or imaginary, reproduce the mean of a
real completely multiplicative weight on primitive norms.
The approximation holds in mean square, uniformly for weights
bounded by one, as soon as the area tends to infinity.
A bound for the concentration of divisors
then controls how many pairs can give the same integer.
The lower bound leaves open positive lower density for each sign.
\end{abstract}
\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*{\l@section}[2]{\addvspace{.29em}\@dottedtocline{1}{0pt}{1.8em}{#1}{#2}}
\makeatother
\tableofcontents
\clearpage
\section{How often is the number of prime factors odd?}\label{sec:signs}

For how many integers $n\le X$ does $n^2+1$ have an odd number
of prime factors, counted with multiplicity?
The polynomial form of Chowla's conjecture predicts
$(1/2+o(1))X$. We give a lower bound for this count and for its
even counterpart. The argument works with either sign of the
discriminant.

Write $\omega(m)$ and $\Omega(m)$ for the numbers of prime
factors of a positive integer $m$, respectively without and
with multiplicity, and put $\lambda(m)=(-1)^{\Omega(m)}$.
All logarithms are natural. We use
\[
        L=\log X,\qquad \ell=\log L,\qquad
        \beta=2\log 2-1=0.38629436\ldots .
\]
Throughout the paper,
\[
        F(x)=x^2+b x+c,\qquad b,c\in\Z,\qquad
        b^2-4c\text{ is not a square}.
\]

\begin{thm}\label{th:signs}
There are constants $0<c_F<1$ and $C_F>0$ such that,
for all sufficiently large $X$ and for each $s\in\{-1,1\}$,
\begin{equation}\label{eq:main}
  \#\{c_F X<n\le X:\lambda(F(n))=s\}
             \ \ge\ X L^{-\beta}\exp(-C_F\sqrt{\ell}).
\end{equation}
For some $A_F>0$ the lower bound still holds when we impose
\begin{equation}\label{eq:population}
 \begin{split}
       2\ell-A_F\sqrt\ell\le\omega(F(n))\le\Omega(F(n))
                                     &\le2\ell+A_F\sqrt\ell,\\
       d\mid F(n),\quad c_F X\le d\le X
                                     &\quad\text{for some }d.
 \end{split}
\end{equation}
With these conditions the count for each sign is
$X L^{-\beta}\exp(O_F(\sqrt\ell))$.
\end{thm}

The last estimate is two-sided. Its upper bound already follows
from the lower bound on $\omega(F(n))$ in
\eqref{eq:population}. Indeed, $\sum_{c_F X<n\le X}\tau(F(n))
\ll_F XL$, whereas each of these values has at least
$2^{2\ell-A_F\sqrt\ell}$ divisors. We include the details in
Section~\ref{sec:integers}. Thus one would need to count more
values with fewer prime factors to improve the exponent in
\eqref{eq:main}. The theorem counts occurrences of the two signs.
It gives no comparable lower bound for changes of sign between
successive arguments. Nor does agreement of the logarithmic
exponents give a positive proportion of each sign within
\eqref{eq:population}.

\question{How many prime signs must be prescribed?}
For $F(n)=n^2+1$ one may change the sign at every odd prime
independently, even as $X$ varies. We first give a criterion
which also allows all prescribed primes to tend to infinity.

Let $K=\Q(\sqrt{b^2-4c})$, with narrow ideal class group $G$.
Write $\NN$ for ideal norm and $[\ra]$ for the narrow class
of an ideal $\ra$. Call the norms of nonzero integral ideals in
the identity class \emph{principal norms}. They are the norms
of nonzero algebraic integers, taken totally positive in a real
field. For a completely multiplicative $f:\mathbb N\to\{-1,1\}$
put
\begin{equation}\label{eq:distance}
 D_f(X)=\min_{\chi:G\to\{\pm1\}}
     \sum_{\substack{\NN\rp\le X\\f(\NN\rp)\ne\chi([\rp])}}
                  \frac1{\NN\rp},
\end{equation}
where $\rp$ runs over prime ideals and $\chi$ over group
homomorphisms, including the trivial one.

\begin{thm}\label{th:uniform}
Fix $\delta>0$. Whenever $D_f(X)\ge\delta$,
Theorem~\ref{th:signs} holds with $f$ in place of $\lambda$.
The constants and the threshold for $X$ depend only on $F$
and $\delta$. One may choose $f$ afresh for each $X$.
\end{thm}

For $n^2+1$ the class group is trivial. The sum in
\eqref{eq:distance} counts each negative sign at a prime
$p\equiv1\bmod4$ with weight $2/p$, and a negative sign at
$2$ with weight $1/2$. Inert primes give no contribution.
In particular $f(2)=-1$ alone suffices.
Here are two ways to meet the hypothesis for any $F$.

\begin{enumerate}
\item If $m$ is a fixed principal norm with $f(m)=-1$, each
$\chi$ has a disagreement at a prime factor of a corresponding
ideal. Hence $D_f(X)\ge1/m$ for $X\ge m$.
\item Fix $0<u<v<1$ and prescribe $f(p)=-1$ at the rational
primes in $(X^u,X^v]$ that are principal norms. Their prime
ideals contribute $(\log(v/u))/|G|+o(1)$ by the prime ideal
theorem in narrow classes. One can, for example, put all
other signs equal to one, counting only factors in this range
which are principal norms.
\end{enumerate}

For a fixed $f$ this gives a dichotomy. Either $f$ is one on
all principal norms, or both signs occur with the lower bound
\eqref{eq:main}. In the first case $f(F(n))=1$ whenever
$F(n)>0$, by taking the norm of
$\pm(n+(b+\sqrt{b^2-4c})/2)$ with the appropriate sign.
In this case $f(\NN\ra)$ depends only on the narrow class of
$\ra$. Indeed, multiply any two ideals of the same class by a
common integral ideal of the inverse class. Thus the function
on classes is well defined and is a homomorphism by
multiplicativity. The converse follows by factoring ideals.

\subsect{A single sign at a growing prime}
A negative sign at one large principal norm may contribute very
little to \eqref{eq:distance}. There is still a bound that is
best possible in the exponent of $X$ for a prime of size
$X^{\theta+o(1)}$ with $0<\theta<1$.

\begin{thm}\label{th:moving}
There are positive constants $c_1,c_2,C$ depending only on $F$
such that, for all sufficiently large $X$, if $m\le c_1X$ is
a principal norm and $f(m)=-1$, then, for each sign $s$,
\begin{equation}\label{eq:moving}
 A_s=\#\{c_2 X/\sqrt m<n\le X:f(F(n))=s\}
      \ge \max\{1,(X/m)\exp(-C L/\ell)\}.
\end{equation}
For each fixed $t>1$ one also has
\begin{equation}\label{eq:momentmoving}
   A_s\gg_{F,t} X m^{-t/(t-1)}
              L^{-(2^t-t-1)/(t-1)+o(1)} .
\end{equation}
\end{thm}

For $m=p$ prime, put $f(j)=(-1)^{v_p(j)}$. Since the monic
quadratic has at most two roots modulo $p$, there are at most
$2(X/p+1)$ negative values even up to $X$. Thus for
$p=X^{\theta+o(1)}$ as above the minimum of $A_{-1}$ over all
choices of the other prime signs is $X^{1-\theta+o(1)}$.
The lower endpoint in \eqref{eq:moving} may be much smaller
than the one in \eqref{eq:main}.

\subsect{Why a local condition can fail}
For $n^2+5$ take $f(2)=-1$ and let $f$ agree with the
nonprincipal character modulo four on odd numbers. For even
$n$ we have $n^2+5\equiv1\bmod4$. For odd $n$ we have
$n^2+5\equiv6\bmod8$. Thus $f(n^2+5)=1$ in both cases,
although $f(2^{v_2(n^2+5)})$ varies. In fact $f$ equals one
on every $a^2+5d^2>0$. Remove the square of the common
factor and use the same two congruences according to whether
the remaining arguments have opposite parity or are both odd.
This illustrates the need to test all the characters in
\eqref{eq:distance}. It also gives an exception to
\cite[Conjecture~2.5]{Ter} with the local admissibility
condition of Definition~2.4 in the cited arXiv version.
This issue concerns the extension to general multiplicative
functions. It has no bearing on the predictions for $\lambda$.

\subsect{A factorisation from neighbours}
For $F(n)=n^2+1$, colour the fraction $d/a$ in lowest terms
by $\lambda(a^2+d^2)$. If $d/a<g/e$ are neighbours in a Farey
sequence, then $ag-de=1$ and
\begin{equation}\label{eq:gauss}
   (a^2+d^2)(e^2+g^2)=(ae+dg)^2+1 .
\end{equation}
An edge with opposite colours gives a negative sign at $n=ae+dg$.
For example, the fractions $1/3$ and $1/2$ give $10\cdot5=7^2+1$.
For a first indication of what has to be counted, consider three
pairs of neighbours in the Farey sequence of order $25$,
\[
 \begin{array}{c|c|c|r}
    d/a & g/e & (a^2+d^2)(e^2+g^2)& ae+dg\\ \hline
    1/13 &2/25 &170\cdot629&327\\
    9/17 &8/15 &370\cdot289&327\\
    7/23 &4/13 &578\cdot185&327 .
 \end{array}
\]
All three have opposite colours. They count only once in
\eqref{eq:main}.

Our first task is to find $\gg_F X$ edges of each sign at height
$\asymp_F\sqrt X$, with bounded degree at every vertex.
Positive edges come from triangles. For negative edges we show
that a typical short angular interval contains both colours.
Every such interval must contain two consecutive fractions
with different colours. The bound we need for this step compares
a mean on such an interval to the mean on the whole circle. We state it separately as Theorem~\ref{th:sector}.

The second task is to count distinct integers. Most vertices
have about $\ell$ prime factors in their norms, so a first
bound for the number of representations is $2^{2\ell+o(\ell)}$.
Only divisors of $F(n)$ in a fixed interval of ratios near $X$
can serve as first factors. We show that this saves a factor
$L\exp(-O_F(\sqrt\ell))$ in the multiplicity bound. To do so,
we control the largest possible concentration of the logarithms
of divisors after specifying how many prime factors lie in each
of a sequence of ranges. No independence of the two colours
or of the prime factors at neighbouring vertices is assumed.

\subsect{Relation to earlier work}
Cassaigne, Ferenczi, Mauduit, Rivat and S\'ark\"ozy
\cite[Conjectures~1 and 2, p.~349]{CFMRS} asked for infinitely many occurrences of both
signs for polynomial values under the appropriate non-square
condition, and recalled Chowla's stronger prediction.
Borwein, Choi and Ganguli \cite[Theorems~2.2--2.4]{BCG}
used Pell equations and, for monic quadratics, the identity
$F(n)F(n+1)=F(F(n)+n)$. Srinivasan \cite{Sri15,Sri}
treated families of irreducible quadratics and proved infinitude
for $n^2+D$ for every fixed nonzero integer $D$.
Ter\"av\"ainen \cite[Theorem~2.3]{Ter} obtained infinitude
for products of distinct translates of $n^2+1$. Corollary~2.1 of \cite{Ter}
gives a positive proportion of each sign for products of
linear factors under the non-square condition, and
Theorem~2.2 gives $\gg_P\sqrt X$ for a family of reducible
cubics. The sign counts here concern a single fixed irreducible
quadratic. Results on averaging over the coefficients, such
as \cite[Theorem~1.5]{BST}, answer a different question.

For $n^2+1$ two recent preprints pursue related constructions.
Wang \cite[Theorem~4.1]{Wang} considers prescribing a finite
set of local prime divisibilities together with the Liouville
sign. Lin \cite[Theorem~1 and Section~6]{Lin} studies disjoint
pairs $n^2+1=mq$, $u^2+1=2mV$, with $q$ prime and
$\Omega(V)\le3$. Detecting whether the signs differ in
such a pair still depends on the parity of $\Omega(V)$.

The question of recovering a multiplicative function from
quadratic values goes back at least to the work of Feh\'er
and K\'atai \cite{FK,FK2} on sets of uniqueness.
Section~\ref{sec:moving} compares Theorem~\ref{th:moving}
with the quantitative result in \cite[Theorem~1.3]{Trace}
for the three polynomials $n^2+1,n^2+2,n^2-2$.

The exponent $\beta$ has a precedent in the divisor problem
without signs. Tenenbaum \cite[Theorem~1]{Ten} proved a lower bound
$X/(\log X)^{\beta+o(1)}$ for a divisor of a polynomial value
in $(X/2,X]$, as recorded in \cite[(1.2)]{FQ}. The interval for
$d$ in \eqref{eq:population} has a constant depending on $F$.
Ford and Qian \cite[Theorem~1 and Corollary~2]{FQ} determine the
order of the unsigned count with a divisor in $(y,2y]$ for
$y\le X^{1-\delta}$, for fixed $\delta>0$ and sufficiently
large $y$. Their logarithmic exponent in this range is smaller.
The proof in Section~\ref{sec:moving} uses the moment bound
\cite[Theorem~3]{Ten}. For recent refinements under the
additional assumption of no fixed prime divisor see
\cite[Corollary~1.2]{BT}. The proof of
Theorems~\ref{th:signs} and~\ref{th:uniform} instead uses
a conditional moment estimate proved in
Section~\ref{sec:concentration}. The context is the study of
the concentration of divisors, including \cite{MT}.

For the angular estimate we adapt the decomposition by prime
ranges of Matom\"aki and Radziwi\l\l\ \cite{MR}. For a recent refinement
of the range decomposition on the integers see \cite{Men}.
J\"arviniemi
and Ter\"av\"ainen \cite{JT} developed a related argument on
the circle of Gaussian directions for products of two and three
Gaussian primes. We work with primitive norms, where the aim is
cancellation of signs at any growing area. In particular we need
to control multiples on the same ray in the error of the
decomposition. The analytic input on prime ideals is Coleman's
zero-free region \cite{Coleman}, in the form recalled in
\cite[Theorem~2.5]{KOP}. Ku\'s \cite[Theorems~1.7 and 1.10]{Kus}
studies fixed sectors and short radial intervals. Burgin
and Giannitsi \cite[Theorems~A and C]{BG} obtain estimates
uniform in the starting angle for wider sectors in the Gaussian
setting. Their discussion of the single row $m+i$ in
\cite[Section~5]{BG} explains why almost-everywhere results
alone need not control a fixed quadratic. We use the determinant
in \eqref{eq:gauss} to pass from many directions to the
constant term one.

\subsect{Reading the proof}
Section~\ref{sec:edges} reduces the theorem to estimates for
coloured edges and their multiplicities. Sections~\ref{sec:sectors}
and \ref{sec:bands} deduce the edge count from the sector theorem, proved in
Sections~\ref{sec:angles}--\ref{sec:iteration}. The conversion
of edges into integers in Sections~\ref{sec:concentration}--\ref{sec:integers}
uses only the size and degree bounds for the edge families.
For Theorem~\ref{th:moving} one can pass directly from the
geometry of Section~\ref{sec:sectors} and the sector theorem
to Section~\ref{sec:moving}.

\section{Edges and their multiplicities}\label{sec:edges}

Set
\[
  \Delta_F=b^2-4c,\qquad \alpha=(b+\sqrt{\Delta_F})/2,\qquad
  K=\Q(\alpha).
\]
Take the positive square root if $\Delta_F>0$, and the root
with positive imaginary part otherwise. Write a bar for the
nontrivial automorphism of $K$. For $v=(a,d)$ write
$z_v=a+d\alpha$ and $Q(v)=z_v\overline{z_v}$.
If $w=(e,g)$, direct multiplication gives
\begin{equation}\label{eq:edge}
   \overline{z_v}z_w=n(v,w)+(ag-de)\alpha,\qquad
   n(v,w)=ae+bde+cdg .
\end{equation}
In particular $ag-de=1$ implies
\begin{equation}\label{eq:norm}
                 F(n(v,w))=Q(v)Q(w).
\end{equation}

Fix $0<t_*<1$ small enough in terms of $F$. We use primitive
integer vectors $v=(a,d)$ with $a>0$, $0\le d/a\le t_*$.
We call this region the cone and order its vectors by increasing
slope. On the cone we have
\[
       Q(v)\asymp_F a^2,\qquad n(v,w)\asymp_F ae .
\]
In a real field both embeddings of $z_v$ are positive. We
can ensure all these statements by continuity at slope zero.
An edge is an ordered pair in the cone with $ag-de=1$.
For $f$ as in Theorem~\ref{th:uniform}, its sign is the product
of the colours $f(Q(v))$ and $f(Q(w))$. By \eqref{eq:norm} this is the desired
sign at $n(v,w)$.

\begin{prop}\label{pr:edges}
Under the hypothesis of Theorem~\ref{th:uniform},
for each sign there is a family of $\gg_F X$ distinct edges
of that sign, of bounded degree at every vertex, with
\[
   \gamma X\le Q(v),Q(w)\le X,\qquad
                   \gamma X<n(v,w)\le X
\]
for some $\gamma>0$. Here and below the implicit constants for
this construction, including the one denoted by $\gg_F$, may
also depend on the fixed parameter of Theorem~\ref{th:uniform}.
\end{prop}

\begin{prop}\label{pr:convert}
Let $\gamma>0$, $\sigma>0$ and $D>0$ be fixed. Take any family
of at least $\sigma X$ distinct edges in the ranges of
Proposition~\ref{pr:edges}, of degree at most $D$.
After discarding at most half the family, every remaining
edge satisfies \eqref{eq:population} at $n=n(v,w)$ with $c_F=\gamma$
and a sufficiently large constant $A_F$. Among the remaining
edges, at most
\begin{equation}\label{eq:maxmultiplicity}
                   L^\beta\exp(C\sqrt\ell)
\end{equation}
give any one integer. Here $A_F,C$ and the threshold for $X$
may depend on $F,\gamma,\sigma,D$.
\end{prop}

Together the two propositions imply the lower bounds of
both theorems. We first give the algebraic part of
the conversion, including the case of a nonmaximal order.

\question{How many choices does one divisor leave?}
Let $\OO$ be the ring of integers of $K$ and put
$m_0=[\OO:\Z[\alpha]]$. The content of $z\in\OO\setminus\{0\}$
is the largest positive integer $m$ such that $z\in m\OO$.
The content of $z_v$ divides $m_0$. Indeed,
$m_0\OO\subseteq\Z[\alpha]$, so that $z_v=m u$ with $u\in\OO$
implies $m\mid m_0a$ and $m\mid m_0d$. This also applies to
$n+\alpha$.

In the imaginary case the argument of $z_v$ is continuous
near slope zero. In the real case the continuous coordinate is
$\tfrac12\log (z_v/\overline{z_v})$. Multiplication by the
allowed units, all units in the imaginary case and totally
positive units in the real case, shifts the coordinate by
integral multiples of a fixed positive period. In the
imaginary case we view the argument modulo $2\pi$ first.
Shrink $t_*$ so that the range in the cone has length less
than one period. Each ideal has at most one generator in the
cone.

\begin{lem}\label{lem:choices}
For given $n$ and $d$ the number of edges with $n(v,w)=n$
and $Q(v)=d$ is at most $\tau(m_0)$.
\end{lem}
\begin{proof}
By \eqref{eq:edge} the ideal of $\overline{z_v}$ divides
$(n+\alpha)$ and has norm $d$. At an inert or ramified prime
the norm specifies the exponent uniquely, if it is possible.
At a split prime $p$, let $r_1,r_2$ be the two exponents
in $(n+\alpha)$. Then $\min(r_1,r_2)\le v_p(m_0)$ by the
content bound. With their sum specified, the two exponents
in a divisor can be chosen in at most $1+v_p(m_0)$ ways.
Multiplying over $p$ gives the asserted bound on ideals.
Conjugation and the cone determine $z_v$, and then
\eqref{eq:edge} determines $z_w$.
\end{proof}

This lemma is the only place where we need to bound the number
of choices for a fixed divisor. The restriction on the cone
prevents an extra factor from units in a real field.

\subsect{Why the leading coefficient matters}
For $G(n)=a_0n^2+bn+c$ with $a_0>1$, the identity
$a_0G(n)=(a_0 n)^2+b(a_0 n)+a_0 c$ would require the argument
of a monic polynomial to lie in $0\bmod a_0$. For this new
monic polynomial \eqref{eq:edge} gives the additional condition
$e(a+bd)\equiv0\bmod a_0$. The construction of opposite colours
below does not ensure this congruence.

\section{From short sectors to adjacent fractions}\label{sec:sectors}

Let $K$ now be any fixed quadratic field. Denote by $\HH$ the
set of nonzero integral ideals in the principal narrow class.
Write $\NN$ for ideal norm. For $\ra\in\HH$ take a generator
$z$, totally positive in a real field. Put
\[
  t(z)=\begin{cases}
           \arg z&\text{in an imaginary field},\\[2pt]
           \frac12\log(z/\bar z)&\text{in a real field}.
         \end{cases}
\]
The period $P_K$ is $2\pi/\#\OO^\times$ in the first case
and the logarithm of the generator greater than one of the
totally positive units in the second. Hence
\[
           \theta(\ra)=t(z)/P_K\pmod{1}
\]
is an additive coordinate under multiplication of ideals in
$\HH$. We use representatives in a fixed half-open interval of
length $P_K$ for $t$. An ideal is primitive if it is divisible
by no $(m)$ with $m\ge2$ an integer. In $\HH$ this is equivalent
to the generator having content one.

Let $\HHp$ be the set of primitive ideals of $\HH$. For
$1\le h\le Y$ and a real completely multiplicative function
$f$ with $|f|\le1$, define
\[
 A_f(x;Y,h)=
  \sum_{\substack{\ra\in\HHp,\ Y\le\NN\ra<2Y\\
                   \theta(\ra)\in[x,x+h/Y)}} f(\NN\ra)
 \qquad(x\in\T),
\]
with the interval read on the circle. Set
\[
      S_k(f)=\sum_{\substack{\ra\in\HHp\\Y\le\NN\ra<2Y}}
                      f(\NN\ra)e(k\theta(\ra)),\qquad
                   e(u)=\exp(2\pi i u).
\]

\begin{thm}\label{th:sector}
For $Y\to\infty$ and any $h=h(Y)\to\infty$ with $h\le Y$,
\begin{equation}\label{eq:sector}
     \sup_f \int_0^1\left| A_f(x;Y,h)/h-S_0(f)/Y\right|^2
                                          \dd x=o_K(1),
\end{equation}
where the supremum is over all real completely multiplicative
$f$ of modulus at most one. For $f=1$ and $f=\lambda$,
$S_0(f)/Y$ tends respectively to $\kappa_1>0$ and zero.
Here $\kappa_1$ is the area in integral basis coordinates of
the region of representatives of norm in $[1,2)$, divided by
$\zeta(2)$.
\end{thm}

For instance, in $\Z[i]$ this gives $\kappa_1=\pi/(4\zeta(2))$.
Subtracting the signed count from the unsigned count and
dividing by two counts the negative signs. Their density per
unit $h$ in the sectors thus converges in mean square to
$\pi/(8\zeta(2))$ in this example.

\subsect{The geometric construction}
Take the Farey fractions of order $R=\lfloor \rho_1\sqrt X\rfloor$
in $[0,t_*]$. The constant $\rho_1>0$ is small enough that
even with denominators up to $2R$ the upper bounds on $Q$ and
$n$ hold. There are $\asymp_F R^2$ fractions by M\"obius inversion
in the triangle of numerators and denominators.

Consecutive vectors $v,w$ have determinant one. To recall why,
start with $0/1,1/1$ and insert the mediant $v+w$ of neighbours
when the order reaches the sum of their denominators. For two
vectors of determinant one every integral vector between their
rays is a positive integral combination of them, so the first
new fraction is the mediant. Both new determinants are one.
Restriction to $[0,t_*]$ preserves adjacency.

For each consecutive pair, take the three edges on $v,v+w,w$.
The product of their signs is one. Choose a positive edge.
Different pairs have different mediants, of denominator greater
than $R$. Each old vertex lies in at most two of the triangles,
and the chosen edges are distinct. This gives the positive family.

For the negative family the map
\[
               u\longmapsto t(1+u\alpha)/P_K
\]
is strictly increasing on $[0,t_*]$ after decreasing $t_*$
if necessary. The derivative at zero is $\Im\alpha/P_K$
in the imaginary case and $(\alpha-\bar\alpha)/(2P_K)$ in
the real case. Take an open arc $I$ strictly inside the image.
Fix a sufficiently small $\rho_2>0$ depending only on $F$
and set $Y=\rho_2 R^2$. In Section~\ref{sec:bands} we deduce
from the sector theorem and $D_f(X)\ge\delta$ that there is
a fixed $h\ge1$ with the following property. For all sufficiently
large $X$, a set of starting points of measure at least $|I|/2$
gives intervals inside $I$ of length $h/Y$ containing both
colours on ideals in $\HHp$ of norm at most $Y$.

For each such ideal use the generator $z$ with direction in
the chosen lift of $I$. By the index of the order, $m_0z$ lies in $\Z[\alpha]$. In the basis $1,\alpha$
its coordinates are $O_F(\sqrt Y)$, since the norm is $O_F(Y)$
and the directions stay in a compact part of the positive
cone. The first coordinate is positive and at most $R$ by
the choice of $\rho_2$. Divide both coordinates by their greatest
common divisor. The direction is unchanged, and the norm
changes by a rational square. More explicitly, if $d_0$ is
the common factor removed and $v$ is the resulting vector,
then $d_0^2 Q(v)=m_0^2\NN((z))$. Since $f$ takes values in $\{-1,1\}$, the reduced fraction
has the colour $f(\NN((z)))$ of the original ideal.

Each interval just found contains two fractions of different
colours and hence a consecutive pair with opposite colours.
An edge can be counted on a set of starting points of measure
at most $h/Y$. There are $\gg_F Y/h\gg_F X$ such edges, at
most two at any vertex.

Finally the number of primitive vertices with $Q(v)\le\gamma_0 X$
is $O_F(\gamma_0 X)$ for fixed $\gamma_0>0$ and large $X$.
In both families remove their incident edges, taking $\gamma_0$
small enough to leave $\gg_F X$ edges. Now \eqref{eq:norm} and
$F(n)=n^2+O_F(n+1)$ give $n>\gamma_0 X/2$ for large $X$.
This reduces Proposition~\ref{pr:edges} to the two-colour
assertion just stated.

\section{Producing the two colours in one window}\label{sec:bands}

Why measure agreement with characters by \eqref{eq:distance}?
If $D_f(X)=o(1)$, just $o(X)$ ideals of $\HH$ of norm
at most $X$ have negative sign. Each must contain a prime
of disagreement, which divides $O_K(X/\NN\rp)$ ideals.
Thus a family of $\gg X$ negative edges of bounded degree
would be impossible. We prove a converse by comparing two
ways of inserting prime factors into the same ideal. Three
such comparisons will express a prime sign as a square
outside a small exceptional set.

\begin{lem}\label{lem:class}
Fix $\delta>0$ and let $Y=cX$ with $c$ bounded above and
below by fixed positive constants. If $D_f(X)\ge\delta$,
there are $\gg_{K,\delta}Y$ ideals of each sign in $\HH$
of norm at most $Y$, for all sufficiently large $X$.
The threshold can also depend on the bounds for $c$.
\end{lem}

\begin{proof}
Write $\eta Y$ for the smaller of the two counts and let $s$
be a majority sign. We may assume $\eta$ is small in terms
of $K$ and $\delta$. We first transfer the problem to all
integral ideals.

Choose an integral ideal $U_A$ in each narrow class $A$,
with $U_1=(1)$, and put $M=\max_A\NN U_A$, $Z=Y/M$.
The number of integral ideals of norm at most $V$ in any
one class is $\asymp_K V$ for large $V$. For example, on
multiplying by a fixed integral ideal of the inverse class,
count generators lying in that fixed ideal, in a fundamental
region for the units and with norm bounded by a fixed multiple
of $V$. This counts lattice points in the dilation by
$\sqrt V$ of a bounded region of positive area with piecewise
smooth boundary.

Put $\chi(A)=f(\NN U_A)$. The ideals $U_AU_B$ and $U_{AB}$
can be multiplied by each of $\gg_K Y$ ideals of class
$(AB)^{-1}$ and norm at most $Y/M^2$. At most $2\eta Y$ of
the multipliers give a product of sign different from $s$
in either multiplication. Thus $\chi(A)\chi(B)=\chi(AB)$.
It follows that
\[
               g(\ra)=f(\NN\ra)\chi([\ra])
\]
is completely multiplicative on ideals. On multiplying the
ideals of each class $A$ by $U_{A^{-1}}$, we see that
\begin{equation}\label{eq:minority}
     E=\{\ra:\NN\ra\le Z,\ g(\ra)\ne s\}
                  \quad\text{satisfies}\quad |E|\ll_K\eta Z .
\end{equation}

Fix $0<\epsilon<1/10$ in terms of $\delta$. We claim that
\begin{equation}\label{eq:almostclass}
    \sum_{\substack{\NN\rp\le Z^{1-\epsilon}\\ g(\rp)=-1}}
                      \frac1{\NN\rp}\ll_{K,\epsilon}\eta ,
\end{equation}
provided $\eta$ is sufficiently small in terms of $K,\epsilon$.
By the prime ideal theorem, the sum of reciprocal norms from
$Z^{1-\epsilon}$ to $X$ is $-\log(1-\epsilon)+o(1)$. Choose
$\epsilon$ to make this less than $\delta/2$. Then
\eqref{eq:almostclass} and \eqref{eq:distance} give the lemma.

\subsect{Primes of norm at least a fixed power of $Z$}
Let $a=\epsilon/16$, $L_Z=\log Z$. For $a\le t\le1-a$ let
$P_t$ be uniform on the prime ideals of norm in $[Z^t,2Z^t)$.
There are $\asymp_{K,a}Z^t/L_Z$ choices. Each experiment
uses finitely many independent draws, reusing a draw when its
parameter occurs again. Equalities of two distinct parameters
on sets of measure zero may be ignored.

For $u,v\ge a$ and $u+v\le 1-a$, choose also an independent
integral ideal $C$ uniformly up to norm $Z^{1-u-v}/4$.
If $g(P_u)g(P_v)\ne g(P_{u+v})$, at least one of $P_uP_v C$
and $P_{u+v}C$ lies in $E$. Integrating over the indicated
triangle gives
\begin{equation}\label{eq:triangle}
       \iint\prob\big(g(P_u)g(P_v)\ne g(P_{u+v})\big)
                                       \dd u\dd v\ll_{K,a}\eta .
\end{equation}
Indeed, fix an ideal in $E$. There are at most $1/a$ choices
for any prime factor of norm at least $Z^a$. For each ordered
pair of such prime factors the cofactor is determined and
the probability of the three specified choices is
$O_{K,a}(L_Z^2/Z)$. The norms restrict $(u,v)$ to an area
$O(1/L_Z^2)$. With one prime factor the probability is
$O_{K,a}(L_Z/Z)$ on a strip of area $O(1/L_Z)$. Now use
\eqref{eq:minority}.

For $8a\le t\le1-2a$ and $a\le x\le2a$ use the three pairs
\[
       (t/2+x,t/2-x),\qquad (t/2,x),\qquad(t/2-x,x).
\]
Each lies in the triangle and each change of variables has
constant nonzero Jacobian. When all three relations hold,
\[
   g(P_t)=g(P_{t/2+x})g(P_{t/2-x})
         =g(P_{t/2-x})^2g(P_x)^2=1 .
\]
Thus \eqref{eq:triangle} gives
\begin{equation}\label{eq:largepeel}
        \int_{8a}^{1-2a}\prob(g(P_t)=-1)\dd t\ll_{K,a}\eta .
\end{equation}
Each prime ideal of norm between $Z^{9a}$ and $Z^{1-\epsilon}$
is available on an interval of length $(\log 2)/L_Z$, with
probability $\gg_{K,a} L_Z/\NN\rp$. This proves the corresponding
part of \eqref{eq:almostclass}.

\subsect{Small primes}
Let $\mathcal B$ be the set of prime ideals with
$\NN\rp<Z^{9a}$ and $g(\rp)=-1$. Write
$T=\sum_{\rp\in\mathcal B}1/\NN\rp$.
For each such $\rp$ put $w=(\log\NN\rp)/L_Z$. For
$1/3\le t\le1/2$ compare
\[
                         \rp P_t C,\qquad P_{t+w} C,
\]
this time with $C$ uniform up to norm $Z^{1-t-w}/4$.
Unless one of the drawn primes has negative sign, the products
have opposite signs and at least one belongs to $E$.

Integrate in $t$ and sum with weight $1/\NN\rp$. The two
drawn primes contribute an error $O_{K,a}(T\eta)$ by
\eqref{eq:largepeel}, since both parameters stay in
$[8a,1-2a]$. The same bound holds for $P_{t+w} C\in E$
by the one-prime count in \eqref{eq:triangle}.
For $\rp P_t C\in E$, a given decomposition with $\rp$ fixed
has probability $O_{K,a}(L_Z Z^w/Z)$ on an interval of
length $O(1/L_Z)$. The weight cancels $Z^w$. With
$\nu(\ra)=\#\{\rp\in\mathcal B:\rp\mid\ra\}$, this gives
\[
       \frac{T}{6}\ll_{K,a} T\eta+
         \frac1Z\sum_{\ra\in E}\nu(\ra)
         \ll_{K,a}T\eta+\sqrt{\eta(T+T^2)} .
\]
The last step uses Cauchy--Schwarz and the second moment over
all ideals up to norm $Z$, counting multiples of one prime
or of two distinct primes. For sufficiently small $\eta$
we obtain $T\ll_{K,a}\eta$, proving \eqref{eq:almostclass}.
\end{proof}

\subsect{Passing to primitive ideals}
Each $\ra\in\HH$ is uniquely $(m)\rv$ with $m$ a positive
integer and $\rv\in\HHp$. Its sign is unchanged. Up to norm
$Y$ the terms with $m>B$ number $O_K(Y/B)$. The other ideals
give at most $B$ copies of any $\rv$. Taking $B$ large enough,
Lemma~\ref{lem:class} gives $\gg_{K,\delta}Y$ primitive ideals
of each sign. We can discard norms below $\xi Y$ for sufficiently
small fixed $\xi>0$. For each sign $s$ choose a dyadic annulus
$[V_s,2V_s)\subseteq(0,Y]$ with $V_s\asymp_{K,\delta}Y$ and
$\gg_{K,\delta}Y$ such ideals, using endpoints $2^{-j}Y$.
Ideals at the exact upper endpoint have negligible count by
\eqref{eq:idealcount}.

Use the same window of length $h/Y$ in both annuli. Its area
parameter in Theorem~\ref{th:sector} is $h_s=hV_s/Y$.
Apply the theorem to $1$ and $f$ and take half the first count
plus $s/2$ times the second. For $h\to\infty$ with $h/Y\to0$,
the count of sign $s$ divided by $h_s$ differs in mean square
by $o(1)$ from the total of this sign in that annulus divided
by $V_s$, which is bounded below. Thus each sign occurs in
the window outside a set of starting points of measure $o(1)$.
The exceptional set may change with the scale. This deduction
gives no conclusion at a prescribed starting point.

For the arc $I$ of Section~\ref{sec:sectors}, one can now fix
$h$ so that for all large $X$ the exceptional measure for
either sign is less than $|I|/8$, uniformly over the allowed
$f$. Otherwise there would be counterexamples with $h$ tending
to infinity and $Y>h^2$. Discarding intervals crossing the
endpoints costs $O(h/Y)$. This proves the assertion needed for
Proposition~\ref{pr:edges}.

\section{Angular sums on a quadratic field}\label{sec:angles}

We prove Theorem~\ref{th:sector} in the next four sections.
All constants may depend on $K$. Write
$\psi_k(\ra)=e(k\theta(\ra))$ for
$\ra\in\HH$, $k\in\Z$. We need three estimates for angular
sums. They apply respectively to primitive ideals, to a sparse
set of frequencies, and to prime ideals.

\subsect{Counting and spacing}
The number of nonzero integral ideals of norm at most $V$ is
\begin{equation}\label{eq:idealcount}
              r_K V+O_K(\sqrt V),\qquad
                  r_K=\operatorname*{res}_{s=1}\zeta_K(s).
\end{equation}
Indeed, for the primitive quadratic character of the field the
coefficients of $\zeta_K$ are the convolution of $1$ with that
character. Split the hyperbola at $\sqrt V$ and use bounded
partial sums of the character.
In a fixed integral basis, the chosen representatives of
$\HH$ of norm at most $V$ have coordinates $O_K(\sqrt V)$.
This follows in the real case from the bounded ratio of
the two embeddings. For each dyadic annulus the conversion
from those coordinates to norm and $t$ has constant nonzero
Jacobian in absolute value. In the real embeddings one uses
$(\sqrt r e^t,\sqrt r e^{-t})$ and in the complex embedding
$\sqrt r e^{it}$.

\begin{lem}\label{lem:ls}
For $V,U\ge1$ and arbitrary coefficients $a_{\ra}$,
\begin{equation}\label{eq:ls}
 \sum_{|k|\le U}
 \left|\sum_{\substack{\ra\in\HHp\\\NN\ra\le V}}
                a_{\ra}\psi_k(\ra)\right|^2
       \ll (U+V)\sum_{\substack{\ra\in\HHp\\\NN\ra\le V}}
                 |a_{\ra}|^2 .
\end{equation}
For coefficients on all of $\HH$ up to norm $V$, replace
the last sum by
\[
           \sum_{\rv\in\HHp}
                \left|\sum_{m\ge1}a_{(m)\rv}\right|^2,
\]
extending the coefficients by zero.
\end{lem}
\begin{proof}
Distinct primitive representatives, after choosing adjacent
lifts of their angles, have nonzero integral determinant in
basis coordinates. If it were zero they would be rational
multiples, hence equal up to sign by primitivity, giving the
same ideal. At the ends of the fundamental interval one can
shift by a unit of one period without affecting primitivity
or the bound $O_K(\sqrt V)$ for the coordinates. The determinant
is $O_K(V)$ times the angular distance for nearby directions,
using the two parametrisations above. The spacing on the circle
is therefore $\gg_K1/V$. Apply the additive large sieve
\cite{MV}. The extension follows by writing each generator as
its positive integer content times a primitive generator.
\end{proof}

\subsect{A sparse family}
We will use the next bound only for long coefficients and a
small power of $Y$ frequencies. We give details of the
cancellation in the Gram matrix since the two real embeddings
do not give a circular annulus.

\begin{lem}\label{lem:sparse}
There is $\eta>0$ such that if $Y^{9/10}\le V\le Y$ and
$\mathcal T\subseteq[-Y,Y]\cap\Z$ has at most $Y^\eta$
elements, then
\[
  \sum_{k\in\mathcal T}\left|
      \sum_{\substack{\ra\in\HH\\ V\le\NN\ra<2V}}
                b_{\ra}\psi_k(\ra)\right|^2
       \ll V\sum_{\ra}|b_{\ra}|^2 .
\]
\end{lem}
\begin{proof}
For $1\le |k|\le2Y$ we show that
\begin{equation}\label{eq:gram}
     \sum_{\substack{\ra\in\HH\\V\le\NN\ra<2V}}\psi_k(\ra)
                    \ll V^{1-\delta}
\end{equation}
for a fixed $\delta>0$. When $|k|\le V^{1/4}$, integration
over the annulus of representatives gives zero by the constant
Jacobian. Comparing unit squares with that integral costs
$O((1+|k|)\sqrt V)$ by the boundary length and the gradient
bound $O(|k|/\sqrt V)$ away from the boundary.

Otherwise choose an integral basis $1,\xi$ and write
$z=x+y\xi$. Up to a fixed nonzero constant the third derivative
in $x$ of $t(z)$ equals $\Im(z^{-3})$ in the complex case and
$z^{-3}-\bar z^{-3}$ in the real case. Multiplying by the
norm to the power $3/2$ gives a constant multiple of
$\sin(3t)$ or $\sinh(3t)$. Remove angles where its absolute
value is at most $V^{-1/16}$. The zeros are simple on the
fixed interval and the removed regions have $O(V^{15/16}+\sqrt V)$
points by area and perimeter.

Divide the remaining absolute values into dyadic ranges of
sizes $v$. Each horizontal line meets a given range in a bounded
number of intervals. Indeed the rays bounding the angular
pieces are straight and the norm conditions are quadratic.
On each interval the third derivative of the phase
$kt(z)/P_K$ has constant sign and absolute value comparable to
$\Lambda=|k|v V^{-3/2}$. The classical third derivative bound
on an interval of length at most $M\asymp\sqrt V$ is
\[
                 \ll M\Lambda^{1/6}+M^{1/2}\Lambda^{-1/6}.
\]
For completeness, on an interval of length $N\le M$ use
van der Corput differencing up to $H=\lfloor\Lambda^{-1/3}\rfloor$.
Shorter intervals than $H$ can be estimated trivially here.
The second derivative test on the difference of shift $r\le H$
gives $O(N(r\Lambda)^{1/2}+(r\Lambda)^{-1/2})$, since the
third derivative has fixed sign. Thus the original square
is $O(N^2/H+N^2(H\Lambda)^{1/2}+N(H\Lambda)^{-1/2})$.
This gives the displayed bound. In our ranges
\[
        V^{-3/2+3/16}\ll\Lambda\ll V^{10/9-3/2},
\]
so both terms save a power of $V$ over $\sqrt V$. There are
$O(\sqrt V)$ lines and $O(\log V)$ ranges. This proves
\eqref{eq:gram}.

The diagonal entries of the Gram matrix of the angular
vectors are $O(V)$ by \eqref{eq:idealcount}. By
\eqref{eq:gram} each off-diagonal row sum in absolute value
is $O(Y^\eta V^{1-\delta})$. Take $\eta<9\delta/10$ and
apply the row sum bound and duality.
\end{proof}

\subsect{The prime factor in the last range}
Let $\PP$ consist of the prime ideals of rational prime norm in
$\HH$. We record the consequence of the zero-free
region used below.

\begin{lem}\label{lem:primes}
We have $\#\{\rp\in\PP:D\le\NN\rp<2D\}\asymp_K D/\log D$
for large $D$. For any fixed $\xi_0>0$, any $A>0$,
$Y^{\xi_0}\le D\le Y$, $D\le D'\le2D$ and $1\le |k|\le 2Y$,
\begin{equation}\label{eq:prime}
     \sum_{\substack{\rp\in\PP\\ D\le\NN\rp<D'}}
            \psi_k(\rp)\ll_{K,\xi_0,A}D(\log Y)^{-A}.
\end{equation}
\end{lem}
\begin{proof}
The first statement follows from the prime ideal theorem in
narrow classes, since the ideals above inert primes contribute
$O(\sqrt D)$. For the second, the angular character on narrow
principal fractional ideals extends to a unitary Hecke
character on all fractional ideals. To see the extension,
adjoin generators of the finite quotient one at a time,
taking a root in the circle at each step. The archimedean
component is prescribed on totally positive generators. On
such generators the angular weight in the two real embeddings
is $z^{\pi i k/P_K}\bar z^{-\pi i k/P_K}$ for the $k$th
power. In the imaginary case the weight is
$(z/|z|)^{k\#\OO^\times}$.
Take the $k$th power and average its products with characters
of the narrow class group. This restricts the ideal sum to
$\HH$. All the resulting characters have fixed bounded finite
conductor and nonzero angular type of size $O_K(|k|)$.
None is a power of the norm since the angular parameter
has no component in the norm direction.

Put $L_Y=\log Y$. By Coleman's zero-free region
\cite[Theorem~2]{Coleman}, as stated in
\cite[Theorem~2.5]{KOP}, these $L$-functions have no zeros in
\[
            \Re s\ge1-c_K L_Y^{-3/4},\qquad |\Im s|\le Y^5 .
\]
Indeed the denominator from the infinite type and the height
is $O_K(L_Y^{2/3}(\log L_Y)^{1/3})$. The possible real
exceptional character has zero angular type. For negative
heights use conjugation, which reverses the angular type. For bounded
parameters one uses nonvanishing on the line one and
compactness. In the inner half of this region up to height
$Y^4$ the logarithmic derivative is $O_K(L_Y^{C})$.
For example, take discs centred just to the right of one
at distance $c_K L_Y^{-3/4}/8$ from that line, of radius
$c_K L_Y^{-3/4}$. The Euler product bounds the central
logarithm by $O_K(\log L_Y)$ and the functional equation
and convexity bound its real part above by $O_K(L_Y)$ in
the disc. Borel--Carath\'eodory and Cauchy's estimate give
the assertion, with the Euler product used further right.

For the von Mangoldt sum smooth the ends on scale
$D L_Y^{-B}$, with $B$ large in terms of $A$. By
\eqref{eq:idealcount} the cost is
$O((D L_Y^{-B}+\sqrt D)L_Y)$. In the Mellin integral of
the negative logarithmic derivative truncate at height $Y^4$
and shift from $1+1/L_Y$ to $1-L_Y^{-7/8}$. The transform of
the rescaled weight decays faster than any power of the height
at the cost of fixed powers of $L_Y$. Thus the horizontal
integrals and the tails are negligible. The new vertical
integral is
$\ll D L_Y^{C_B}\exp(-\xi_0 L_Y^{1/8})$.
Remove the higher powers and inert primes at cost
$O_K(\sqrt D L_Y^2)$ and use partial summation.
\end{proof}

\section{Removing one prime without losing the angular spacing}\label{sec:ranges}

From now on $f$ is real and completely multiplicative with
$|f|\le1$. Write $S_k=S_k(f)$ as in Section~\ref{sec:sectors}.
We will estimate $S_k$ by choosing a range of primes according
to $k$. This section gives one approximation for each range
and a bound for the cost of raising a prime sum to a power.

\subsect{One interval of primes}
Fix $B$ large enough to exclude ramified primes, and take
$B<B'\le(\log Y)/10$. Let $\PP_B$ consist of the $\rp\in\PP$
with $B\le\log\NN\rp<B'$. Write
\[
        M=\sum_{\rp\in\PP_B}\frac1{\NN\rp},\qquad
        w(\ra)=\sum_{\substack{\rp\in\PP_B\\\rp\mid\ra}}1 .
\]
By Lemma~\ref{lem:primes}, summing over complete dyadic intervals
gives $M\gg_K\log(B'/B)$ when the ratio is sufficiently large.
Assume $M\ge1$. Divide $[e^B,e^{B'})$ into intervals
$[D,e^\Delta D)$ with $0<\Delta\le1/4$, shortening the last
one at the right if necessary. Let $\PP_D'$ be the primes of
$\PP_B$ in such an interval. Define
\begin{align*}
 P_D(k)&=\sum_{\rp\in\PP_D'} f(\NN\rp)\psi_k(\rp),\\
 R_D(k)&=\sum_{\substack{\rr\in\HHp\\
                          Y/D\le\NN\rr<2Y/D}}
        \frac{f(\NN\rr)}{1+w(\rr)}\psi_k(\rr).
\end{align*}
\begin{lem}\label{lem:remove}
Uniformly in the above ranges,
\begin{equation}\label{eq:remove}
 \sum_{|k|\le Y}
  \left| S_k-\sum_D P_D(k) R_D(k)\right|^2
       \ll_K Y^2\left(M^{-1}+\Delta+B^{-1}+Y^{-1/5}\right).
\end{equation}
\end{lem}
\begin{proof}
We first compare coefficients at primitive ideals. Suppose
$w(\ra)>0$ with no square of a prime from $\PP_B$ dividing
$\ra$. Removing any one of the $w(\ra)$ primes leaves a
primitive ideal in $\HH$ with $w(\rr)=w(\ra)-1$. Thus
the factors $1/(1+w(\rr))$ sum to one when the norm
conditions agree. This is the prime-divisor identity often
called Ramar\'e's identity. Complete multiplicativity gives the same original weight
$f(\NN\ra)$ for every choice. With repeated primes each term
has weight at most $1/w(\ra)$, so the sum of the weights
still does not exceed one.

All products have norm at most $3Y$. The number of ideals
in this range divisible by $\rp^2$ for some $\rp\in\PP_B$
is $O(Y e^{-B})$ by \eqref{eq:idealcount}. Replacing the prime
norm by $D$ in the bounds for $\NN\rr$ can affect only the
two intervals $[Y,e^\Delta Y]$ and $[2Y,2e^\Delta Y]$, containing
$O(Y\Delta+\sqrt Y)$ ideals in total.

For the ideals with $w=0$ we bound their number by
\[
      M^{-2}\sum_{\NN\ra\le3Y}(w(\ra)-M)^2 ,
\]
where the sum is now over all integral ideals. For any ideal
$\rd$ the number of its multiples up to norm $3Y$ is the
count in \eqref{eq:idealcount} at $3Y/\NN\rd$. In the expansion,
the main term contributions of distinct primes factor, leaving
at most $3r_K YM$ before division by $M^2$. There are
$O(Y^{1/10})$ primes involved and $M\ll\log Y$, so the total
error before division is $O(Y^{4/5})$. The primitive part of
\eqref{eq:remove} now follows from \eqref{eq:ls}.

It remains to account for products $\rp\rr$ that fail to be
primitive. Since $\rr$ is primitive, $\rp$ lies above a split
prime $p$ and $\overline{\rp}\mid\rr$. Thus the product is
$(p)\rv$ with $\rv\in\HH$ primitive. For each $\rv,p$ there
are at most two choices of $\rp$ and then $\rr$ is determined.
These products have exactly the direction of $\rv$.
After grouping by direction, the sum of the squared coefficients
is bounded by a constant times
\begin{equation}\label{eq:rayerror}
  \sum_{\substack{p,q\ge e^B\\p,q\ {\rm prime}}}
     \#\{\rv\in\HH:\NN\rv\le3Y/\max(p,q)^2\}
   \ \ll\ Y\sum_{p,q\ge e^B}\frac{1}{\max(p,q)^2}
   \ \ll\ \frac{Y}{B},
\end{equation}
where the middle sum is also over primes. For the last bound,
group the maximum in dyadic intervals $[U,2U)$ and use
$\pi(2U)^2\ll U^2/(\log U)^2$. Applying
Lemma~\ref{lem:ls} to the grouped coefficients proves the claim.
\end{proof}

The pairs in \eqref{eq:rayerror} are essential. A bound for the
number of nonprimitive products alone would not give the
required estimate for their angular sum.

\subsect{Powers of a prime sum}
The power used in the next section is allowed to grow with
$Y$. In particular a bound with an unspecified constant
depending on that power would not suffice.

\begin{lem}\label{lem:power}
Let $P(k)$ be an angular sum with coefficients of modulus at
most one over a subset of $\PP$ in $[D_0,2D_0]$ in norm,
with $D_0\ge2$.
Let $R(k)$ be an angular sum over primitive ideals of $\HH$
up to norm $V$ with coefficients of modulus at most one.
For an integer $u\ge1$ put $Z=D_0^u V$. If $Z\ge Y$, then
\begin{equation}\label{eq:power}
   \sum_{|k|\le Y}|P(k)^u R(k)|^2
       \ll_K Z^2\exp(C_K u\log(2u))
                       (1+u\log(2D_0))^2 .
\end{equation}
\end{lem}
\begin{proof}
Write a product as $(m)\rv=\rb\rr$, where $\rb$ is the
product of the $u$ prime ideals and $\rr,\rv$ are primitive.
Multiplying by $\overline{\rb}$ shows that
$m\mid\NN\rb$, since $\rr$ is primitive. In particular
$m\le(2D_0)^u$. Let $\omega_0$ count the distinct ideal prime
divisors from the chosen subset. Then $\omega_0((m))\ll u$
by comparing norms. For a fixed product, choosing the ordered
$u$ prime factors determines $\rr$, so its coefficient
$a_{(m)\rv}$ is bounded in modulus by
$(C u+\omega_0(\rv))^u$.

For all $W\ge1$ we have
\[
   \sum_{\NN\rv\le W}\exp(\omega_0(\rv))\ll_K W,\qquad
   \sum_{\NN\rv\le W}(C u+\omega_0(\rv))^{2u}
                                 \ll_K W(C_K u)^{2u}
\]
over all integral ideals. For the first estimate expand
$\prod_{\rp}(1+(e-1)\ind_{\rp\mid\rv})$ over the chosen prime
ideals and count multiples. The sum of the reciprocals of
their norms is bounded. For the second estimate use
$x^{2u}\le (2u)!\exp x$ for $x\ge0$.

Put $Z'=2^u Z$ and $M_0=(2D_0)^u$. By Cauchy--Schwarz,
the sum of the squared coefficients grouped by direction
is at most
\[
  \left(\sum_{m\le M_0}\frac1m\right)
    \sum_{m\le M_0}m
       \sum_{\substack{\rv\in\HHp\\\NN\rv\le Z'/m^2}}
             |a_{(m)\rv}|^2
   \ll_K Z'(C_Ku)^{2u}(1+\log M_0)^2 .
\]
Use Lemma~\ref{lem:ls} up to norm $Z'$, absorbing the extra
powers of two in \eqref{eq:power}.
\end{proof}

\section{Using the reality of the coefficients}\label{sec:reality}

A prime sum weighted by $f$ need not be small at a given
nonzero frequency. The sign of $f(p)$ may, for example,
be chosen to match the real part of an angular character.
We first show that a sum over a long cofactor is small at
each nonzero frequency. A weighted Gram matrix will then
control the product of the two sums on a sparse set of
frequencies.

\begin{lem}\label{lem:single}
Fix $0<\xi_0<1/10$ and suppose $Y^{9/10}\le V\le Y$.
Let $|b(\ra)|\le1$ on $\HH$ and suppose that
$b(\rp\ra)=b(\ra)$ for every $\rp\in\PP$ of norm less
than $Y^{\xi_0}$. For $1\le |k|\le Y$,
\begin{equation}\label{eq:single}
  \sum_{\substack{\ra\in\HHp\\ V\le\NN\ra<2V}}
        f(\NN\ra)b(\ra)\psi_k(\ra)=o_{K,\xi_0}(V)
\end{equation}
uniformly in $f,b,k$ and $V$.
\end{lem}
\begin{proof}
Fix an integer $m\ge1$ and a large $M_*\ge1$. Choose $m$
disjoint intervals of norms $[Y^{s_i},Y^{t_i})$ with
\[
             0<s_i<t_i<\min(\xi_0,1/(20m)).
\]
Write $\PP_i$ for the primes of $\PP$ in interval $i$ and
$M_i=\sum_{\rp\in\PP_i}1/\NN\rp$. We can have $M_i\ge M_*$
for every $i$ and all sufficiently large $Y$ by taking the
ratios $t_i/s_i$ sufficiently large. This follows by summing
the prime ideal theorem over dyadic intervals. All endpoints
in the exponents are now fixed.

Let $w_i(\ra)$ count the distinct divisors of $\ra$ from
$\PP_i$, and insert the weight
$W(\ra)=\prod_i(w_i(\ra)/M_i)$ in \eqref{eq:single}.
Over all integral ideals we have
\begin{equation}\label{eq:insert}
     \sum_{\NN\ra\le2V}(W(\ra)-1)^2
       \le 2r_K V\big((1+1/M_*)^m-1\big)+o(V).
\end{equation}
Expand the two moments. By \eqref{eq:idealcount} the main
terms are $2r_K V$ times the moments for independent
divisibility events of probabilities $1/\NN\rp$. The counts
in the disjoint ranges then have expectations $M_i$ and
variances at most $M_i$. There are $O_{K,m}(Y^{1/10})$ tuples
even in the second moment and the individual counting errors
are $O_K(\sqrt V)$. This proves \eqref{eq:insert}. By
Cauchy--Schwarz the cost of insertion divided by $V$ is
$\ll_K ((1+1/M_*)^m-1)^{1/2}+o(1)$.

Choose one $\rp_i$ from each interval and write
$\ra=\rr\prod_i\rp_i$, $P=\prod_i\NN\rp_i$. The cofactor
$\rr$ is in $\HHp$ and $b(\ra)=b(\rr)$. We may drop the
condition that the product be primitive while keeping
$\rr$ primitive. Indeed for fixed primes there are at most
\[
             O_K\left(\frac VP\sum_i\frac1{\NN\rp_i}\right)
\]
cofactors divisible by one of the conjugate primes. These
are the only possible failures since the chosen prime norms
are distinct and unramified. Summing and dividing by
$\prod_i M_i$ gives $o(V)$.

Next divide each interval into subintervals of logarithmic
length between $\Delta/2$ and $\Delta$, with
$0<\Delta<1/(2m)$ fixed. For one choice of subintervals,
write $D_i$ for their lower endpoints and $D=\prod_iD_i$.
Replace $[V/P,2V/P)$ by $[V/D,2V/D)$ in the sum over $\rr$.
The cost per tuple is
$O_K(m\Delta V/P+\sqrt{V/P})$ by \eqref{eq:idealcount}.
Since $P\le Y^{1/20}$ this costs $O_K(m\Delta V)+o(V)$
after summation and normalisation.

The sum has now separated. On a prime subinterval containing
$N$ ideals, choose $|\zeta|=1$ making the rotated prime sum
real and nonnegative. The coefficients $f(\NN\rp)$ are real,
so Cauchy--Schwarz gives
\begin{align*}
 \left|\sum_{\rp} f(\NN\rp)\psi_k(\rp)\right|^2
       &\le N\sum_{\rp}\big(\Re(\zeta\psi_k(\rp))\big)^2\\
       &\le \frac{N}{2}\left(N+
                           \left|\sum_{\rp}\psi_{2k}(\rp)\right|\right).
\end{align*}
By the prime ideal theorem, $N\asymp_{K,\Delta} D_i/\log D_i$
on each subinterval. By Lemma~\ref{lem:primes} the last sum
is $o(N)$ uniformly, since $2k\ne0$. Thus the prime sum has
modulus at most $3N/4$ for large $Y$.

The sum over $\rr$ has modulus $O_K(V/D)$. For interval $i$
the sum of $N/D_i$ over its subintervals is at most
$e^\Delta M_i$. The separated expression, including the
normalisation, is therefore bounded by
$O_K(V e^{m\Delta}(3/4)^m)$. First take $m$ large, then
$M_*$ large and $\Delta$ small, and finally let $Y$ grow.
All the relative errors can be made arbitrarily small.
\end{proof}

\begin{lem}\label{lem:weighted}
Use Lemma~\ref{lem:remove} with
$B=\xi_0\log Y$, $B'=(\log Y)/10$, and divide into intervals
of logarithmic length between $\Delta/2$ and $\Delta$, with
$\xi_0,\Delta>0$ fixed and sufficiently small. Suppose
$\mathcal T\subseteq\{k:1\le |k|\le Y\}$ has at most $Y^\eta$
elements, with $\eta$ as in Lemma~\ref{lem:sparse}. Then
\[
     \left(\sum_{k\in\mathcal T}
         \left|\sum_D P_D(k)R_D(k)\right|^2\right)^{1/2}
                  =o_{K,\xi_0,\Delta}(Y).
\]
\end{lem}
\begin{proof}
For one such interval containing $N$ prime ideals put
$V=Y/D$ and $r_k=R_D(k)/V$. We have
\[
      \sum_{k\in\mathcal T}|r_k|^2\ll_K1,\qquad
                  \max_{k\in\mathcal T}|r_k|=o(1).
\]
The first bound follows from Lemma~\ref{lem:sparse} since
$Y^{9/10}\le V\le Y$. For the second, apply
Lemma~\ref{lem:single} with $b(\rr)=1/(1+w(\rr))$.
All the primes counted by $w$ have norm at least $Y^{\xi_0}$.

The vectors $u_k=(\psi_k(\rp)/\sqrt N)_{\rp\in\PP_D'}$
are unit vectors. Their pairwise inner products for distinct
frequencies are $o(1)$ uniformly, by Lemma~\ref{lem:primes}
at the differences and $N\asymp_{K,\Delta}D/\log D$.
For any scalars $x_k$ this gives
\[
 \left\|\sum_{k\in\mathcal T}x_k r_k u_k\right\|_2^2
  \le \max_k |r_k|^2\sum_k |x_k|^2
      +o(1)\Big(\sum_k |r_k x_k|\Big)^2
        =o(1)\sum_k |x_k|^2 .
\]
This use of the weights prevents the error in the prime ideal
estimate from being multiplied by the number of frequencies.
By duality, testing against the vector
$(f(\NN\rp)/\sqrt N)_{\rp\in\PP_D'}$ gives
\[
         \Big(\sum_{k\in\mathcal T}|P_D(k)R_D(k)|^2\Big)^{1/2}
                          =o(NV).
\]
Finally $\sum_D NV\ll_{K,\xi_0}Y$ by the reciprocal prime
sum on this range. Add the bounds by the triangle inequality.
\end{proof}

\section{Choosing the prime range at each frequency}\label{sec:iteration}

We now prove Theorem~\ref{th:sector}. The main point is to
show that the nonzero frequencies up to a small fixed fraction
of $Y$ carry little of the squared mass. More precisely,
\begin{equation}\label{eq:lowfreq}
   \lim_{H\to\infty}\limsup_{Y\to\infty}
       \sup_f Y^{-2}\sum_{1\le |k|\le Y/H}|S_k|^2=0 .
\end{equation}
The first range of primes will be fixed once $H$ is chosen.
The later ranges grow rapidly so that the loss in
Lemma~\ref{lem:power} can be paid from the change in the
threshold for a large prime sum.

\subsect{The ranges and thresholds}
Let $\eta$ be as in Lemma~\ref{lem:sparse}. Take a small
constant $a_*>0$ and a large constant $C_*>0$, to be fixed in
terms of $K,\eta$. Starting with a sufficiently large fixed
$B_1$, set
\[
  B_{j+1}=B_j^4,\qquad
  J=\min\{j:B_j\ge C_*\log\log Y\},\qquad
  H=\exp(2B_1^2).
\]
For large $Y$ we have $B_J\le(C_*\log\log Y)^4$.
At index $j$ use Lemma~\ref{lem:remove} with
\[
            B=B_j,\qquad B'=B_j^2,\qquad
                 \Delta=B_j^{-2}.
\]
There are $O(B_j^4)$ intervals at this index. We label their
sums $P_D,R_D$ by their lower endpoints as before. Assign
each $k$ with $1\le |k|\le Y/H$ to the first $j$ for which
\begin{equation}\label{eq:threshold}
        |P_D(k)|\le D^{1-a_j}\quad
        \text{for all intervals at }j,\qquad
        a_j=a_*\left(1-\frac1{j+1}\right).
\end{equation}
Some frequencies may remain unassigned.

Use \eqref{eq:remove} separately on the frequencies assigned
to each $j$. Their disjointness allows us to add the squared
errors. After division by $Y^2$ the total is
\begin{equation}\label{eq:errors}
      \ll_K \sum_{j=1}^J\frac1{\log B_j}+JY^{-1/5}
                \ll_K \frac1{\log B_1}+o(1).
\end{equation}
Here $\log B_j=4^{j-1}\log B_1$. This use of a separate
identity for each $j$ avoids any condition that an ideal
contain a prime from every range simultaneously.

\subsect{Assigned frequencies}
For $j=1$, $D\le H$. By \eqref{eq:ls} the sum of
$|R_D(k)|^2$ for $|k|\le Y/H$ is $O_K(Y^2/D^2)$.
On the frequencies assigned to this index, \eqref{eq:threshold}
and the triangle inequality in the Euclidean norm give
\[
       Y^{-2}\sum_{k\ {\rm assigned\ to}\ 1}
           \left|\sum_D P_D(k)R_D(k)\right|^2
             \ll_K B_1^8\exp(-2a_1 B_1).
\]

For $j>1$ there is an interval at the preceding index with
$|P_{D_0}(k)|>D_0^{1-a_{j-1}}$. Fix a possible $D_0$ and
an interval $D$ at $j$, and put
\[
           u=\left\lceil\frac{\log D}{\log D_0}\right\rceil .
\]
On the frequencies under consideration,
\[
  |P_D(k) R_D(k)|\le
     D^{1-a_j}D_0^{-u(1-a_{j-1})}
                |P_{D_0}(k)^u R_D(k)|.
\]
Now $D\le D_0^u\le DD_0$, so Lemma~\ref{lem:power} applies
with $V=2Y/D$. Summing squares and dividing by $Y^2$ gives
a bound
\begin{equation}\label{eq:replacement}
 \ll_K \exp\big\{
      -2(a_j-a_{j-1})\log D +2a_{j-1}\log D_0
         + C_K u\log(2u)+O(\log B_j)\big\}.
\end{equation}
In particular the rounding cost in $u$ involves $a_{j-1}$
times $\log D_0$. To see that the first term dominates,
use
\[
 a_j-a_{j-1}=\frac{a_*}{j(j+1)},\qquad
 \frac{\log D_0}{\log D}\le B_{j-1}^{-2},\qquad
 \frac{u\log(2u)}{\log D}\ll
                  \frac{\log B_{j-1}}{B_{j-1}} .
\]
The last bound follows from $u\le 1+B_{j-1}^7$ and
$\log D_0\ge B_{j-1}$. Thus for $B_1$ sufficiently large
the bound in \eqref{eq:replacement} is
$O_K(\exp(-c a_* B_j/j^2))$ for some absolute $c>0$.
Taking the union over $D_0$ and applying Cauchy--Schwarz to
the sum over $D$ costs at most a fixed power of $B_j$.
The sum of these bounds for $j>1$ tends to zero with $B_1$,
uniformly in $J$.

\subsect{Unassigned frequencies}
At the final index each unassigned frequency has
$|P_D(k)|>D^{1-a_J}$ for some interval $D$.
Take $u=\lceil \log Y/\log D\rceil$ in
Lemma~\ref{lem:power}, with $V=1$ and $R(k)=1$. Then
$Y\le D^u\le YD=Y^{1+o(1)}$ and
\[
       u\log(2u)\ll\frac{\log Y}{C_*}
\]
by $\log D\ge C_*\log\log Y$. Division by $D^{2u(1-a_J)}$
bounds the number of such frequencies for each interval by
$Y^{2a_*+O_K(1/C_*)+o(1)}$. There are $Y^{o(1)}$ intervals.
Fix $a_*$ small enough and $C_*$ large enough that the
unassigned set $\mathcal T$ has size at most $Y^\eta$.

Apply Lemma~\ref{lem:remove} to this set with the parameters
of Lemma~\ref{lem:weighted}. The proof of the removal lemma
allows subintervals of any logarithmic length at most $\Delta$.
Here we use equal logarithmic lengths by rounding the number
of subintervals up. They are at least $\Delta/2$, as required
for the uniform prime counts.
By that lemma the squared error divided by $Y^2$ is
$O_K(1/\log(1/\xi_0)+\Delta)+o(1)$.
Lemma~\ref{lem:weighted} makes the remaining squared sum
$o_{K,\xi_0,\Delta}(Y^2)$.

Take the limsup as $Y$ tends to infinity, then let $\xi_0$
and $\Delta$ tend to zero and $B_1$ tend to infinity.
All estimates were uniform in $f$. Together with
\eqref{eq:errors} this proves \eqref{eq:lowfreq}, since the
frequency sum decreases as $H$ increases.

\subsect{The constant term}
For $f=1$, $S_0=\kappa_1Y+o(Y)$ by counting primitive lattice
points. Indeed the region is a dilation by $\sqrt Y$ of a
fixed region with piecewise smooth boundary. M\"obius inversion
on the content gives the factor $1/\zeta(2)$ and an error
$O_K(\sqrt Y\log Y)$.

For $f=\lambda$, on all nonzero integral ideals write
\[
      a(\ra)=\lambda(\NN\ra)\ind_{\ra\ \prim},
             \qquad \nu=a*1,\qquad a=\mu_K*\nu,
\]
where $*$ denotes ideal convolution and $\mu_K$ is ideal
M\"obius. We have
\begin{equation}\label{eq:nu}
                \sum_{\rd}\frac{|\nu(\rd)|}{\NN\rd}<\infty .
\end{equation}
Indeed $a$ is multiplicative between blocks supported above
distinct rational primes. On each ideal prime of norm $p$,
$\nu$ vanishes. The total contribution at norm $p^i$ for
$i\ge2$ is at most $(i+1)^3 p^{-i}$ by counting ideals and
their divisors. This proves \eqref{eq:nu}.
For each narrow class character $\chi$ the sum of
$\mu_K(\ra)\chi(\ra)$ up to norm $Y$ is $o_K(Y)$.
One may use the prime ideal theorem in its M\"obius form.
Explicitly, the Dirichlet series is $1/L(s,\chi)$, holomorphic
on $\Re s\ge1$ including at a possible pole of $L$. Apply
Wiener--Ikehara to the two nonnegative sequences
$1+\Re(\mu_K\chi)$ and $1+\Im(\mu_K\chi)$, using also the
conjugate character, and subtract \eqref{eq:idealcount}.
Convolution and \eqref{eq:nu} give $o_K(Y)$ for the twisted
sums of $a$ by dominated convergence. Averaging over $\chi$
proves $S_0=o(Y)$.

\subsect{Return to the interval}
The Fourier coefficients of the angular interval divided
by $h$ are $1/Y$ at zero and of modulus at most
$\min(1/Y,1/(h|k|))$ elsewhere. For each fixed $H$ the
contribution to Parseval's identity of $|k|>Y/H$ is
$O_K((H^2+H)/h^2)$ by \eqref{eq:ls} on successive dyadic
ranges. Use \eqref{eq:lowfreq} on the nonzero lower
frequencies and the evaluation of $S_0$. First taking
$Y,h\to\infty$ and then $H\to\infty$ proves
Theorem~\ref{th:sector}.

\section{How many divisors can lie close together?}\label{sec:concentration}

We turn to Proposition~\ref{pr:convert}. A divisor of a squarefree
integer is a choice of a subset of its primes. On taking logarithms,
the divisors become subset sums. Our probability space will first
fix the numbers of prime factors in logarithmic intervals. Within
each interval we will sample primes independently, with replacement.
The next lemma bounds the largest fraction of subset sums that fit
in one interval of length one. The order of the variables matters
on the right hand side.

\begin{lem}\label{lem:concentration}
Let $u_1,\ldots,u_r$ be independent real random variables.
Suppose that, for $t_i\ge1$ and a fixed $C\ge1$,
\[
           \sup_x\prob(u_i\in[x,x+1])\le C/t_i .
\]
Let $\mathcal D_r$ be the maximum, over intervals of length
one, of the fraction of the $2^r$ labelled subsets
$J\subseteq\{1,\ldots,r\}$ with $\sum_{i\in J}u_i$ in that
interval. For every integer $d\ge2$,
\begin{equation}\label{eq:conc}
 \EE \mathcal D_r^d\le
   2^d\left(2^{-r}+C\,3^d\sum_{i=1}^r
                 \frac{2^{-(r-i)}}{t_i}\right)^{d-1}.
\end{equation}
\end{lem}

For example, if the logarithms come in increasing ranges of size
$t$, the gain $1/t$ for a variable is multiplied by a factor
$1/2$ for every variable in a later range. We will have more
than $(\log 2)^{-1}\log(L/t)$ later variables, up to an error
$O_F(\sqrt\ell)$. This is where the inequality $2\log 2>1$
enters the proof.

\begin{proof}
For $0\le m\le r$ define the function
\[
  G_m(x)=2^{-m}\sum_{J\subseteq\{1,\ldots,m\}}
                \ind_{[0,1]}\left(x-\sum_{i\in J}u_i\right),
      \qquad V_j(m)=\int_\R G_m(x)^j\dd x .
\]
In particular $V_1(m)=1$. If all the sums in a given selection
lie in one interval of length one, then the intervals of
length two starting at those sums have a common intersection
of length at least one. Since lengthening the intervals to
the right gives a function bounded by $G_m(x)+G_m(x-1)$,
\begin{equation}\label{eq:extend}
              \mathcal D_m^d\le 2^d V_d(m).
\end{equation}

Write $G=G_m$ and condition on $u_1,\ldots,u_m$, denoting
conditional expectation by $\EE_m$. For each $j\ge1$ and
each $x$ we have
\begin{equation}\label{eq:mixed}
     \EE_m G(x-u_{m+1})^j
           \le \frac{2^j C}{t_{m+1}}V_j(m).
\end{equation}
To verify this, expand the power into intersections of $j$
unit intervals. Each nonempty intersection contributes with
probability at most $C/t_{m+1}$. Its length could be arbitrarily
small, even zero. After extending all intervals one unit to
the right, every such intersection has length at least one.
Their total normalised count is thus at most
$\int_\R (G(y)+G(y-1))^j\dd y\le 2^j V_j(m)$.
This also explains why discrete distributions cause no
difficulty.

We have $G_{m+1}(x)=(G(x)+G(x-u_{m+1}))/2$.
For $1\le j<d$, interpolation between $V_1(m)$ and $V_d(m)$
gives
\[
              V_j(m)V_{d-j}(m)
                       \le V_d(m)^{(d-2)/(d-1)} .
\]
Put $U_m=(\EE V_d(m))^{1/(d-1)}$. Expand $G_{m+1}^d$, use
\eqref{eq:mixed} on each mixed term and integrate. The two
pure terms together give $2^{1-d}V_d(m)$. Jensen's inequality
therefore gives
\[
       U_{m+1}^{d-1}
         \le 2^{1-d}U_m^{d-1}
           +\frac{C(3/2)^d}{t_{m+1}}U_m^{d-2}.
\]
The right hand side is bounded by
$(U_m/2+C\,3^d/t_{m+1})^{d-1}$, by just the first two
terms of the binomial expansion. Starting at $U_0=1$,
iteration and \eqref{eq:extend} give \eqref{eq:conc}.
\end{proof}

Keeping the dependence on $d$ explicit will allow
$d=\lceil\sqrt\ell\rceil$. A fixed large moment would suffice
if we replaced $\exp(-C_F\sqrt\ell)$ in \eqref{eq:main}
by $L^{-\eps}$.

\section{Prime factors at most vertices}\label{sec:vertices}

We return to the field and the cone of Section~\ref{sec:edges}.
Write $t_0$ for the least power of two at least $10\ell$,
and $T$ for the greatest power of two at most $L/\ell^2$.
In this section and the next, the primes we select are the
rational primes $p$ which split in $K$ and satisfy
\begin{equation}\label{eq:selection}
                           t_0\le\log p<T.
\end{equation}
All are coprime to $m_0\Delta_F$ for sufficiently large $X$.
We group them into the ranges $t\le\log p<2t$ with $t$
dyadic from $t_0$ to $T/2$. We use Mertens' theorem in fixed
arithmetic progressions in the form
\begin{equation}\label{eq:splitmertens}
 \sum_{\substack{p\le x\\p\ {\rm split}}}\frac{2}{p}
               =\log\log x+B_K+o_K(1).
\end{equation}
This follows by taking the classes where the primitive
quadratic character of the field is one.

\begin{lem}\label{lem:vertices}
For every $\alpha_0>0$ there is $A>0$ such that all but at
most $\alpha_0 X$ primitive vertices in the cone with $Q(v)\le X$
satisfy
\begin{align}
  \Omega(Q(v)) &\le \ell+A\sqrt\ell, \label{eq:omega}\\
  \#\{p\mid Q(v):p\text{ selected}\}
         &\ge\ell-A\sqrt\ell,\label{eq:number}\\
  \#\{p\mid Q(v):p\text{ selected},\ \log p\ge2t\}
         &\ge \tfrac45\log(L/t)-A\sqrt\ell
                                    \quad(t_0\le t\le T/2)
                                      \label{eq:later}
\end{align}
for all the indicated dyadic $t$ and all sufficiently large $X$.
\end{lem}
\begin{proof}
The ideal $(z_v)$ has norm $Q(v)$. By the cone restriction
each such ideal accounts for at most one vertex.
Write $\Omega_K$ for the number of prime ideal factors with
multiplicity. Only inert primes cause a difference between the
number of factors and that of the norm, and each such factor
contributes to the content. Thus
\[
           \Omega(Q(v))\le\Omega_K((z_v))+\Omega(m_0).
\]
Above a selected prime at most one of the conjugate ideals can
divide $(z_v)$, again by the content bound. It suffices to
count exceptional ideals among all integral ideals of norm
up to $X$.

For $1<z\le3/2$, uniformly in $z$,
\begin{equation}\label{eq:euler}
          \sum_{\NN\ra\le X} z^{\Omega_K(\ra)}
                            \ll_K X L^{z-1}.
\end{equation}
Indeed this weight is the convolution of $1$ with a nonnegative
multiplicative function taking the value $(z-1)z^{i-1}$ on a
prime ideal power of exponent $i\ge1$. Count multiples by
\eqref{eq:idealcount}. In the resulting Euler product the first
degree terms sum to $(z-1)(\ell+O_K(1))$ by
\eqref{eq:splitmertens}, including the bounded contribution
of inert and ramified primes. The higher degree terms sum to
$O_K(1)$ uniformly, since $z/\NN\rp\le3/4$.
Take $z=1+1/\sqrt\ell$ in \eqref{eq:euler}. Markov's inequality
bounds the number of exceptions to \eqref{eq:omega} by
$O_F(X\exp(-A+O(1)))$ for fixed $A$ and $X$ sufficiently large.

For a subset of the selected primes let $W(\ra)$ count the
distinct prime ideals dividing $\ra$ above that subset and
let $M$ be the sum of $2/p$ over it. In the uniform probability
space of ideals of norm at most $X$,
\begin{equation}\label{eq:second}
      \EE W=M+o(1),\qquad \EE(W-M)^2\le M+o(1)
\end{equation}
uniformly in the subset. To see this, expand the moments and
count the multiples of each prime and each pair of distinct
prime ideals. The main terms for distinct ideals factor.
There are $O(e^{2T})=X^{o(1)}$ terms with individual errors
$O_K(\sqrt X)$ before normalisation, by \eqref{eq:idealcount}.
With all selected primes we have $M=\ell+O_K(\log\ell)$, so
Chebyshev's inequality gives $O_K(X/A^2)$ exceptions to
\eqref{eq:number} for large $X$.

For \eqref{eq:later} take
\[
       s=\sqrt\ell\,(1.05)^j,\qquad
       j\ge0,\quad s\le\log(L/t_0).
\]
Use the primes with $Le^{-s}\le\log p<T$. Now
$M=s+O_K(\log\ell)$, so the probability that $W<0.9s$
is $O_K(1/s)$ by \eqref{eq:second}. Summing this geometric
series gives $O_K(1/\sqrt\ell)$. For any $t$ with
$\log(L/(2t))\ge\sqrt\ell$, take the largest grid point
$s\le\log(L/(2t))$. Its primes are included in those of
\eqref{eq:later}, and $0.9/1.05>4/5$. For other $t$ the
right hand side of \eqref{eq:later} is nonpositive when
$A$ is large. Choosing $A$ in terms of $F,\alpha_0$ proves the
lemma.
\end{proof}

\subsect{From a vertex to an edge}
In the family of Proposition~\ref{pr:convert}, apply
Lemma~\ref{lem:vertices} with $\alpha_0<\sigma/(4D)$ and
discard incident edges. At most a quarter of the family is lost.
For every remaining edge, \eqref{eq:norm} and \eqref{eq:omega}
give
\begin{equation}\label{eq:firstbound}
      \Omega(F(n))\le 2\ell+2A\sqrt\ell,\qquad
      \tau(F(n))\le L^{2\log 2}\exp(O_A(\sqrt\ell)).
\end{equation}
Consequently at most $\tau(m_0)L^{2\log 2}\exp(O_A(\sqrt\ell))$
remaining edges can give a single $n$, by Lemma~\ref{lem:choices}.

Every selected prime has two simple roots of $F$ modulo $p$,
and hence two roots modulo $p^2$. The total number of integers
$n\le X$ with $p^2\mid F(n)$ for some such prime is
\[
               \ll Xe^{-t_0}+e^T\ll X L^{-10}+X^{o(1)} .
\]
By \eqref{eq:firstbound} we lose $o(X)$ edges by discarding
these integers. In particular no selected prime now divides
the norms of both endpoints.

For the integers still represented define the squarefree product
\[
         k(n)=\prod_{\substack{p\mid F(n)\\p\ {\rm selected}}}p.
\]
Let $m_t$ count its prime factors in the range $[t,2t)$ for
$\log p$ and put $r=\sum_t m_t$. Adding
\eqref{eq:number} and \eqref{eq:later} at the two endpoints,
and using \eqref{eq:firstbound}, gives
\begin{equation}\label{eq:profile}
       |r-2\ell|\le 2A\sqrt\ell,\qquad
       \sum_{t'>t} m_{t'}\ge
          \tfrac85\log(L/t)-2A\sqrt\ell
                \quad\text{for every }t.
\end{equation}
In particular $k(n)\le\exp(rT)=X^{o(1)}$. This small size
will permit a direct count by congruences, even though
$F(n)$ itself has size comparable to $X^2$.

\section{Counting distinct arguments}\label{sec:integers}

For a squarefree $k$ put
\[
  \mathcal D(k)=\frac{1}{\tau(k)}
          \sup_{x\in\R}\#\{d\mid k:x\le\log d\le x+1\}.
\]
The following bound allows the end of the short interval
to depend on all the primes.

\begin{lem}\label{lem:bad}
For a constant $C_2$ depending on $F,A$, at most
$O_{F,A}(X L^{-11})$ integers $1\le n\le X$ have a product
$k=k(n)$ satisfying \eqref{eq:profile} and
\begin{equation}\label{eq:bad}
                \mathcal D(k)>L^{-1}\exp(C_2\sqrt\ell).
\end{equation}
\end{lem}
\begin{proof}
First fix the counts $(m_t)$ satisfying \eqref{eq:profile}.
For any possible product $k$ the number of $n\le X$ with
$k\mid F(n)$ is at most
\begin{equation}\label{eq:crt}
                   (X/k+1)2^r\le 2X\,2^r/k ,
\end{equation}
by the Chinese remainder theorem and $k\le\exp(rT)=X^{o(1)}$.
We have only used divisibility, dropping the condition that
no other selected prime divides $F(n)$.

In the range $t$ put
\[
       B_t=\sum_{\substack{p\ {\rm selected}\\ t\le\log p<2t}}
                               2/p=\log 2+o_K(1)
\]
uniformly by \eqref{eq:splitmertens}. Draw $m_t$ primes in
this range independently with replacement, with probabilities
$2/(p B_t)$. Make the draws in the different ranges independent.
List the logarithms $u_1,\ldots,u_r$ in order of increasing
range and in order of drawing within each range. Write $t_i$
for the range of $u_i$. By Chebyshev's bound for primes the
probability of any interval of length one for $u_i$ is
$O_K(1/t_i)$.

Let $\mathcal D_r$ be the variable of Lemma~\ref{lem:concentration}.
For every $z>0$ the sum of $2^r/k$ over products with these
counts and $\mathcal D(k)>z$ is at most
\begin{equation}\label{eq:replacementprob}
            \left(\prod_t \frac{B_t^{m_t}}{m_t!}\right)
                                  \prob(\mathcal D_r>z).
\end{equation}
In fact the draws with distinct primes give equality with
the sum in question, after counting the $m_t!$ orders in each
range. Allowing repetitions adds nonnegative terms because the
subset sums in the lemma are labelled. The independence here
belongs to the upper bound \eqref{eq:replacementprob}, with
no probabilistic assumption on divisors of $F(n)$.

For each $i$, the number $r-i$ is at least the number of
draws in later ranges. By \eqref{eq:profile},
\[
    \frac{2^{-(r-i)}}{t_i}
       \le \exp(2A\log 2\sqrt\ell)\,
             \frac{(t_i/L)^{(8/5)\log 2}}{t_i}
       \le L^{-1}\exp(2A\log 2\sqrt\ell),
\]
since $(8/5)\log 2>1$. Also
$2^{-r}\le L^{-2\log 2}\exp(O_A(\sqrt\ell))$.
With $d=\lceil\sqrt\ell\rceil$ the quantity in parentheses
in \eqref{eq:conc} is at most $L^{-1}\exp(C_1\sqrt\ell)$.
By Markov's inequality,
\[
 \prob(\mathcal D_r>L^{-1}\exp(C_2\sqrt\ell))
     \le 2^d L\exp\!\left(((d-1)C_1-dC_2)\sqrt\ell\right)
     \le L^{-12}
\]
for $C_2>C_1+15$ and large $X$. Finally
\[
          \sum_{(m_t)}\prod_t\frac{B_t^{m_t}}{m_t!}
                 =\exp\Big(\sum_t B_t\Big)\ll_K L
\]
when all nonnegative counts are allowed. Multiplying
\eqref{eq:replacementprob} by $2X$ as in \eqref{eq:crt} and
summing proves the lemma.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{pr:convert}]
Discard the integers in Lemma~\ref{lem:bad}. This costs $o(X)$
edges by \eqref{eq:firstbound} and Lemma~\ref{lem:choices}.
As we discarded at most a quarter of the edges at the vertex
step and $o(X)$ at the square step, more than half the family
remains for large $X$. The surviving products satisfy
\eqref{eq:population} by \eqref{eq:firstbound} and
\eqref{eq:profile}, with the divisor $Q(v)$.

For each such $n$, $k=k(n)$ is coprime to $F(n)/k$.
Fix a divisor $b_0$ of $F(n)/k$. In order to give a first
norm $Q(v)=b_0 d_0$ with $d_0\mid k$, one needs
\[
        \log(\gamma X/b_0)\le \log d_0\le \log(X/b_0).
\]
Cover this interval by $O_\gamma(1)$ unit intervals.
There are $O_\gamma(\tau(k)\mathcal D(k))$ choices for
$d_0$. Summing over $b_0$ bounds the number of possible
first norms by $O_\gamma(\tau(F(n))\mathcal D(k))$.
By Lemma~\ref{lem:choices} each allows at most $\tau(m_0)$
edges. Combine \eqref{eq:firstbound} with the failure of
\eqref{eq:bad} to obtain \eqref{eq:maxmultiplicity}.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{th:signs} and \ref{th:uniform}]
For $\lambda$ each prime ideal of rational prime norm in the
narrow principal class contributes its reciprocal norm to
$D_\lambda(X)$ once its norm is at most $X$. By
Lemma~\ref{lem:primes}, $D_\lambda(X)$ tends to infinity.
For any of the sign
functions under consideration, apply Propositions~\ref{pr:edges} and \ref{pr:convert} to
each sign and divide the number of remaining edges by
\eqref{eq:maxmultiplicity}. Absorb the fixed constants by
increasing $C_F$. This proves \eqref{eq:main} with
\eqref{eq:population}.

For the other direction let $\rho_F(d)$ be the number of
roots of $F$ modulo $d$. This is multiplicative, and
\[
               \sum_{d\le Z}\rho_F(d)/d\ll_F\log(2Z).
\]
Indeed at primes away from $2\Delta_F$, the number of roots
at every positive prime power equals two for split primes
and zero otherwise. At each of the finitely many remaining
primes it is bounded independently of the exponent. To see
this, use $(2n+b)^2\equiv\Delta_F\bmod p^j$. When
$j>v_p(\Delta_F)$, solutions require $v_p(\Delta_F)=2e$
even. Removing $p^{2e}$ gives a unit square congruence with
at most four roots and at most $p^e$ lifts per root for
$2n+b$ modulo $p^j$. Passing back to $n$ costs at most a
factor two. The Euler product and \eqref{eq:splitmertens}
give the bound.

Since $0<F(n)\le C X^2$ in the range of the theorem, pairing
complementary divisors gives
\[
 \sum_{c_F X<n\le X}\tau(F(n))
       \le 2\sum_{d\le \sqrt C X}\rho_F(d)(X/d+1)
       \ll_F X L.
\]
Every integer counted under \eqref{eq:population} contributes
at least $2^{2\ell-A_F\sqrt\ell}$. This proves the claimed
upper bound.
\end{proof}

The proof singles out values with a divisor comparable to $X$
and with roughly twice the usual number of distinct prime
factors. On that set it recovers the logarithmic exponent for
both signs. To reach a positive lower density one would need
information about signs away from this set.

\section{When the prescribed norm grows}\label{sec:moving}

\begin{proof}[Proof of Theorem~\ref{th:moving}]
Keep the cone and arc $I$ of Section~\ref{sec:sectors}.
Use a Farey sequence of order $R=\lfloor c_3\sqrt X\rfloor$,
with $c_3$ sufficiently small in terms of $F$. This time set
\[
                        Y=c_4 R^2/m
\]
where $c_4>0$ is chosen small enough that the conversion
of Section~\ref{sec:sectors} gives denominators at most $R$
for all norms up to $2c_4R^2$ in $I$. Let $\rb\in\HH$
have norm $m$ and write $r=\theta(\rb)$.

Choose a majority colour among the primitive ideals of $\HH$
with norm in $[Y,2Y)$. There are at least $\kappa_1 Y/3$ of
this colour for large $Y$. By Theorem~\ref{th:sector} with
$1$ and $f$, we can fix $h$ large enough, and then $Y_0$,
such that for $Y\ge Y_0$ the majority colour occurs in both
windows
\[
           [x,x+h/Y),\qquad [x-r,x-r+h/Y)
\]
for a set of $x$ of measure at least $|I|/2$ with the first
window inside $I$. Indeed the exceptional measure is the
same for each window by translation, even for varying $r$.
Use the fixed-$h$ argument at the end of
Section~\ref{sec:bands}. Choose $c_1$ in the theorem small
enough to guarantee $Y\ge Y_0$ and $c_1\le1$.

Multiplication by $\rb$ takes an ideal in the second window
to one of opposite colour in the first. Its norm is at most
$2mY=2c_4 R^2$. The reduction to a fraction in
Section~\ref{sec:sectors} works also for this possibly
nonprimitive ideal. By the choice of $c_4$, both
fractions have denominators at most $R$. As there, this gives
$\gg_F Y/h\gg_F X/m$ negative edges of degree at most two.

Discard the edges touching a denominator below
$c_5\sqrt{X/m}$. There are $O(c_5^2 X/m)$ such vertices,
with none when the threshold is at most one. For small
enough $c_5$ we retain $\gg_F X/m$ edges. The denominators
of neighbours sum to more than $R$, so one exceeds $R/2$.
Their product is thus $\gg_F X/\sqrt m$, giving the required
range for $n$. One norm is in $[c_6 X,X]$ with $c_6>0$ fixed.
For the positive sign the triangle construction already gives
$\gg_F X$ edges with both norms in such a range, with no
hypothesis on $f$.

By Lemma~\ref{lem:choices} each $n$ has multiplicity at most
$O_F(\tau(F(n)))$. Uniformly for $1\le j\ll_F X^2$ we have
$\tau(j)\le\exp(O_F(L/\ell))$. The primes at most $\sqrt L$
have exponents $O_F(L)$, and the sum of all the other exponents
is $O_F(L/\ell)$. This proves \eqref{eq:moving}, using also
the existence of at least one edge.

For the other bound, let $\Delta(j)$ be the maximum number
of divisors of $j$ in any $(z,ez]$. Cover $[c_6 X,X]$ by
$O_F(1)$ such intervals. Even when the large factor is the
second, it determines the first given $n$. Thus the
multiplicity is $O_F(\Delta(F(n)))$. Tenenbaum's polynomial
moment bound \cite[Theorem~3, (1.11)]{Ten} gives, for fixed
$t>1$,
\[
   \sum_{\substack{n\le X\\F(n)>0}}\Delta(F(n))^t
                      \ll_{F,t} X L^{2^t-t-1+o(1)} .
\]
One may translate $F$ by a fixed integer to have only positive
values at positive arguments, accounting separately for the
initial terms. H\"older's inequality now yields
\[
    X/m\ll_{F,t} A_s^{1-1/t}
                     \big(X L^{2^t-t-1+o(1)}\big)^{1/t}.
\]
This proves \eqref{eq:momentmoving}.
\end{proof}

For a fixed $m$, taking $t$ arbitrarily close to one recovers
the exponent $\beta+o(1)$ without the restrictions
\eqref{eq:population}, since
$(2^t-t-1)/(t-1)\to\beta$. The preceding sections also give
the restrictions and the explicit order of the secondary
loss in \eqref{eq:main}.

\subsect{Three quadratics for arbitrary primes}
For every prime $p$ there is $D\in\{1,2,-2\}$ such that
$p$ is a principal norm in $\Q(\sqrt{-D})$.
For $p=2$ take $1+i$. For odd $p$ the product of the three
Legendre symbols with numerators $-1,-2,2$ is one, so $p$
splits in at least one of the fields. All three rings are
norm-Euclidean, by rounding both coefficients in the bases
$1,\sqrt{-D}$. In the real case the unit $1+\sqrt2$ has
norm $-1$, allowing a totally positive generator.

Consequently, fixing $0<\rho<1$ and $\alpha<1-\rho/2$, for
each $p\le X^\rho$ there is one choice of $D$ depending only
on $p$ such that every $f$ with $f(p)=-1$ satisfies
\[
   \#\{X^\alpha<n\le X:n^2+D>0,\ f(n^2+D)=s\}
                            \ \ge\ X^{1-\rho-o(1)}
\]
for both signs. In \cite[Theorem~1.3]{Trace} the bound is
given by a recurrence construction in terms of
$\log X/\log\max(3,p)$. For $p=X^{o(1)}$ and fixed $\alpha<1$,
that lower bound is subpolynomial, whereas
\eqref{eq:moving} gives $X^{1-o(1)}$ on a single trace
chosen before the other signs. The positive proportions
in \cite[Appendix~B]{Trace} require additional restrictions
on the signs.

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance in developing
the arguments, drafting the manuscript, testing finite identities,
checking the references and conducting internal reviews.
These are proposed proofs. No part is claimed to have been
verified and understood by a human. The results in this paper
have not been formally verified in Lean.

\end{document}